\documentclass[12pt,reqno]{article}

\usepackage{color}
\usepackage{amssymb}
\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{amsfonts}
\usepackage{amscd}
\usepackage{graphicx}

\definecolor{webgreen}{rgb}{0,.5,0}
\definecolor{webbrown}{rgb}{.6,0,0}
\definecolor{webblue}{rgb}{0,0,.7}

\usepackage[colorlinks=true,
linkcolor=webgreen,
filecolor=webbrown,
citecolor=webgreen,
urlcolor=webblue]{hyperref}

\newcommand{\seqnum}[1]{\href{https://oeis.org/#1}{\rm \underline{#1}}}
\newcommand{\seqdraft}[1]{\href{https://oeis.org/draft/#1}{\rm \underline{#1}}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\Per}{Per}
\DeclareMathOperator{\tr}{tr}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Total-Collapse Primes of Polynomial Maps over \texorpdfstring{$\Fp$}{F_p}:\\
Eighteen Families and Two Related Sequences}
\author{Igor M. Zhuk\\
Independent Researcher\\
\href{mailto:igor.m.zhuk@gmail.com}{\tt igor.m.zhuk@gmail.com}\\
ORCID: \href{https://orcid.org/0009-0003-1670-8388}{\tt 0009-0003-1670-8388}}
\date{}

\begin{document}

\maketitle

\begin{abstract}
For a polynomial map $T : \Fp \to \Fp$ and a nonempty set $A \subseteq \Fp$, a prime $p$ is a \emph{total-collapse prime} for $(T, A)$ if every forward orbit in $\Fp$ eventually enters $A$; when $A$ is $T$-invariant and periodic, every directed cycle of $T$ on $\Fp$ lies in $A$. Extending Vasiga and Shallit's study of $x^2 - 2 \pmod{p}$, we study $18$ polynomial families over $\Fp$: seven odd cubics $\mathcal{K}_n(u) = (u^3 - (n^2 + n + 1)u)/(n(n + 1))$ (\seqnum{A401667}), seven Chebyshev--Dickson squares $V_m(x)^2$ (\seqnum{A401173}; OEIS drafts \seqdraft{A399326}, \seqdraft{A402659}), three Hilbert class field and octic maps (\seqnum{A401959}, \seqnum{A402158}; OEIS draft \seqdraft{A399684}), and $x^2(x - 2)^2$. Using dynatomic factorizations, Stickelberger's parity theorem, the dihedral group $D_7$ for $\Q(\sqrt{-251})$, and Dickson's permutation criterion, we prove necessary conditions for total collapse in each family. Along the cubic ladder $\mathcal{K}_n$ (\seqnum{A398745}), whenever $n^2 + (n + 1)^2 = c^2$ ($n \in \seqnum{A001652}$, $c \in \seqnum{A001653}$), total collapse for $p > n + 1$ requires $c$ prime and $p = c$. We also study sums of $n$-bit one-zero-block primes (\seqnum{A401666}) and certify prime tables across all $20$ sequences.
\end{abstract}



\section{Introduction and general lemmas}

Functional graphs of low-degree polynomials over finite fields $\Fp$ have been studied by Vasiga and Shallit~\cite{VasigaShallit2004} for $x \mapsto x^2$ and $x \mapsto x^2 - 2$, by Silverman~\cite{Silverman2007} in arithmetic dynamics, and by Konyagin et al.~\cite{Konyagin2016} for general cycle bounds. For the squaring map $x \mapsto x^2 \pmod{p}$ with target $\{0, 1\}$, every nonzero element reaches $1$ if and only if $p - 1$ is a power of $2$, recovering $p = 2$ together with the Fermat primes (\seqnum{A019434}). Replacing $x^2$ by the squared Chebyshev--Dickson map $T(x) = (x^2 - 2)^2 \pmod{p}$ with singleton target $\{1\}$ yields a sparse prime sequence (\seqnum{A401173}: $3, 5, 37, 59, 61, 109, 359, 5507, 2117573, \ldots$) constrained by $2$-adic preimage trees and cubic Hilbert class field obstructions~\cite{ZhukUnital2026}.

Throughout this paper, $p$ denotes a prime, $\leg{a}{p}$ denotes the Legendre symbol for odd $p$, and $V_m \in \Z[x]$ denotes the monic Chebyshev--Dickson polynomial of the first kind defined by $V_m(t + t^{-1}) = t^m + t^{-m}$, with $V_0(x) = 2$, $V_1(x) = x$, and $V_m(x) = x V_{m-1}(x) - V_{m-2}(x)$~\cite{LidlNiederreiter1997}. For the indices used below,
\begin{align*}
V_2(x) &= x^2 - 2, & V_3(x) &= x(x^2 - 3), & V_5(x) &= x(x^4 - 5x^2 + 5), \\
V_6(x) &= V_3(x)^2 - 2, & V_7(x) &= x(x^6 - 7x^4 + 14x^2 - 7), & V_8(x) &= V_2(V_2(V_2(x))),
\end{align*}
and $V_9(x) = V_3(V_3(x))$.

\begin{definition}\label{def:collapse}
Let $T \in \Z[1/B][x]$ for a nonzero integer $B$, let $p$ be a prime with $p \nmid B$, and let $A \subseteq \Fp$ be nonempty. We say that $p$ is a \emph{total-collapse prime} for $(T, A)$ if for every $x_0 \in \Fp$ there exists an integer $r \ge 1$ such that $T^{(r)}(x_0) \in A$.
\end{definition}

\begin{lemma}\label{lem:cycles}
Suppose $T(A) \subseteq A$ and every element of $A$ is $T$-periodic. Then $p$ is a total-collapse prime for $(T, A)$ if and only if every directed cycle of the functional graph $(\Fp, T)$ is contained in $A$. Equivalently, $|\{x \in \Fp : T^{(p)}(x) \in A\}| = p$.
\end{lemma}

\begin{proof}
Every forward orbit in the finite set $\Fp$ eventually enters a directed cycle. If all cycles lie in $A$, then every orbit enters $A$. Conversely, suppose there exists a cycle $C \nsubseteq A$. If $C \cap A = \emptyset$, points on $C$ never enter $A$. If $C \cap A \neq \emptyset$, invariance $T(A) \subseteq A$ forces $C \subseteq A$, a contradiction. Since every orbit reaches its cycle in at most $p$ steps and $A$ is invariant, the condition is equivalent to $T^{(p)}(x) \in A$ for all $x \in \Fp$.
\end{proof}

\begin{lemma}\label{lem:commute}
Let $h, g : \Fp \to \Fp$ be maps, and set $T = g \circ h$ and $F = h \circ g$. Then $h$ maps the periodic point set $\Per(T)$ bijectively onto $\Per(F)$, preserving cycle lengths and satisfying $h \circ T = F \circ h$. In particular, $C$ is the unique cycle of $T$ if and only if $h(C)$ is the unique cycle of $F$.
\end{lemma}

\begin{proof}
From $h \circ T = F \circ h$ and $g \circ F = T \circ g$, the maps $h$ and $g$ send $T$-periodic points to $F$-periodic points and conversely. Restricted to $\Per(T)$ and $\Per(F)$, the compositions $g \circ h = T$ and $h \circ g = F$ are bijections, so $h|_{\Per(T)}$ is a cycle-preserving bijection conjugating $T$ and $F$.
\end{proof}

\begin{proposition}\label{prop:singleton}
For a singleton target $A = \{a\}$, Definition~\ref{def:collapse} holds if and only if the functional graph of $T$ on $\Fp$ is connected and its unique cycle contains $a$. Allowing $r \ge 0$ in Definition~\ref{def:collapse} gives an equivalent condition.
\end{proposition}

\begin{proof}
Taking $x_0 = a$ in Definition~\ref{def:collapse} with $r \ge 1$ shows that the forward orbit of $a$ returns to $a$, so $a$ lies on some cycle $C_a$. Any other cycle would be closed under $T$ and disjoint from $C_a$, so its elements could never reach $a$; hence $C_a$ is the unique cycle and the functional graph is connected. The converse is immediate. Allowing $r \ge 0$ does not admit any cycle disjoint from $\{a\}$, so $a$ lies on every cycle and the same condition holds.
\end{proof}

\section{The eighteen polynomial families}

We study the $18$ pairs $(T, A)$ listed in Table~\ref{tab:families}, numbered as Families $00$ through $17$ to match the companion sequence cards and verification programs~\cite{ZhukArchive2026}. Here we set
\begin{align}
P_{251}(z) &= z^7 + 5z^6 + 6z^5 - 2z^4 - 4z^3 + 2z^2 + 9z - 1, \label{eq:P251}\\
\mathcal{K}_n(u) &= \frac{u^3 - A_n u}{B_n}, \qquad B_n = n(n + 1), \qquad A_n = B_n + 1 = n^2 + n + 1. \label{eq:Kn}
\end{align}

\begin{table}[htbp]
\centering
\begin{tabular}{|c|l|c|l|l|}
\hline
Family & Polynomial map $T$ & Target $A$ & Admissible $p$ & OEIS \\
\hline
00 & $V_2(x)^2 = (x^2 - 2)^2$ & $\{1\}$ & all primes & \seqnum{A401173} \\
01 & $(z + 2)(z^3 + 2z - 1) + z$ & $\{-2\}$ & all primes & \seqnum{A401959} \\
02 & $V_3(x)^2 = x^2(x^2 - 3)^2$ & $\{0\}$ & all primes & \seqdraft{A399326} (draft) \\
03 & $(x^2 - 2)^4$ & $\{1\}$ & all primes & \seqdraft{A399684} (draft) \\
04 & $V_5(x)^2$ & $\{0, 1\}$ & all primes & \seqdraft{A402659} (draft) \\
05 & $V_8(x)^2$ & $\{1\}$ & all primes & new \\
06 & $V_9(x)^2$ & $\{0\}$ & all primes & new \\
07 & $V_7(x)^2$ & $\{0, 1\}$ & all primes & new \\
08 & $(z + 2) P_{251}(z) + z$ & $\{-2\}$ & all primes & \seqnum{A402158} \\
09 & $V_6(x)^2$ & $\{4\}$ & all primes & new \\
10 & $D(x) = x^2(x - 2)^2$ & $\Fix(D)$ & all primes & new \\
11 & $\mathcal{K}_2(u) = (u^3 - 7u)/6$ & $\{-1, 0, 1\}$ & $p \ge 5$ & \seqnum{A401667} \\
12--17 & $\mathcal{K}_n(u)$ for $n = 4, 1, 5, 6, 7, 8$ & $\{-1, 0, 1\}$ & $p \ge 5$, $p \nmid B_n$ & new \\
\hline
\end{tabular}
\caption{The $18$ polynomial families and their target sets over $\Fp$.}
\label{tab:families}
\end{table}

For every family except Family~$09$, the target set $A$ is $T$-invariant and consists of periodic points, so Lemma~\ref{lem:cycles} applies: $V_m(1)^2 = 1$ for $m \equiv \pm 2 \pmod{6}$; $V_m(0) = 0$ for odd $m$; $V_m(1) = 1$ for $m \equiv \pm 1 \pmod{6}$; $\mathcal{K}_n(0) = 0$ and $\mathcal{K}_n(\pm 1) = \mp 1$; and $T(-2) = -2$ for Families~$01$ and $08$. For Family~$09$, Proposition~\ref{prop:singleton} applies at $a = 4$.

\begin{remark}\label{rem:V4}
For comparison, the degree-$8$ Chebyshev--Dickson square $V_4(x)^2 = ((x^2 - 2)^2 - 2)^2$ with target $\{1\}$ differs from both $(x^2 - 2)^2$ and $(x^2 - 2)^4$ and has collapsing primes $3, 5, 11, 13$ below $2 \cdot 10^4$. The projective indexing behind the $7 + 7 + 3 + 1$ partition of Families~$00$--$17$ is summarized in Section~\ref{sec:pg32}.
\end{remark}

\section{Necessary conditions for total collapse}

\subsection{The odd cubic ladder (Families 11--17)}

\begin{theorem}\label{thm:cubic}
For every integer $n \ge 1$, the following polynomial identities hold in $\Z[n, u]$:
\begin{align}
u^3 - A_n u - B_n &= (u + 1)(u + n)(u - n - 1), \label{eq:Kminus}\\
u^3 - A_n u + B_n &= (u - 1)(u - n)(u + n + 1), \label{eq:Kplus}\\
B_n^4 \bigl(\mathcal{K}_n(\mathcal{K}_n(u)) - u\bigr) &= u(u^2 - 1)\bigl(u^2 - D_{\mathrm{fix}}\bigr)\bigl(u^4 - A_n u^2 + B_n^2\bigr), \label{eq:Kiter2}
\end{align}
where $D_{\mathrm{fix}} = 2B_n + 1 = n^2 + (n + 1)^2$ (\seqnum{A001844}). Viewing the quartic factor in \eqref{eq:Kiter2} as a quadratic in $u^2$, its discriminant factors as
\[
A_n^2 - 4B_n^2 = D_2^+ D_2^-, \qquad D_2^+ = 3B_n + 1 = (n + 1)^3 - n^3 \text{ (\seqnum{A003215})}, \qquad D_2^- = 1 - B_n.
\]
Let $p \ge 5$ be a prime with $p \nmid B_n$. Then:
\begin{enumerate}
\item If $\leg{D_{\mathrm{fix}}}{p} = 1$, then $\pm\sqrt{D_{\mathrm{fix}}} \in \Fp$ are fixed points of $\mathcal{K}_n$ outside $\{-1, 0, 1\}$, so $p$ is not a total-collapse prime.
\item If $\leg{D_2^+}{p} = \leg{D_2^-}{p} = 1$, then the four roots $u = \frac{1}{2}(\pm\sqrt{D_2^+} \pm \sqrt{D_2^-}) \in \Fp$ form two $2$-cycles outside $\{-1, 0, 1\}$, so $p$ is not a total-collapse prime.
\end{enumerate}
\end{theorem}

\begin{proof}
Identities \eqref{eq:Kminus}--\eqref{eq:Kiter2} hold by direct polynomial expansion. For part~(1), $\sqrt{D_{\mathrm{fix}}} \equiv \pm 1 \pmod{p}$ would imply $2B_n \equiv 0 \pmod{p}$, impossible since $p \ge 5$ and $p \nmid B_n$, while $\sqrt{D_{\mathrm{fix}}} \equiv 0 \pmod{p}$ contradicts $\leg{D_{\mathrm{fix}}}{p} = 1$.

For part~(2), $u = 0$ is not a root of $u^4 - A_n u^2 + B_n^2$ because $p \nmid B_n$, and $u = \pm 1$ is a root only if $p \mid B_n(B_n - 1)$, that is, $p \mid D_2^-$. A common root with $u^2 - D_{\mathrm{fix}}$ occurs only if $p \mid B_n(3B_n + 1) = B_n D_2^+$. Both divisibilities are excluded when $\leg{D_2^+}{p} = \leg{D_2^-}{p} = 1$. Since $4u^2 = (\sqrt{D_2^+} \pm \sqrt{D_2^-})^2$ in $\Fp$, all four roots lie in $\Fp$ and have exact period~$2$ outside $\{-1, 0, 1\}$.
\end{proof}

\begin{corollary}\label{cor:n3}
Among $1 \le n \le 8$, the discriminant $D_{\mathrm{fix}} \in \{5, 13, 25, 41, 61, 85, 113, 145\}$ is an integer square only at $n = 3$ ($D_{\mathrm{fix}} = 25$). For $n = 3$ and every prime $p > 5$, the residues $\pm 5 \bmod p$ are fixed points outside $\{-1, 0, 1\}$, whereas at $p = 5$ we have $\mathcal{K}_3(u) \equiv 3u^3 + u \pmod{5}$, sending $\mathbb{F}_5$ onto $\{-1, 0, 1\}$ in one step. Thus $p = 5$ is the unique total-collapse prime for $\mathcal{K}_3$.
\end{corollary}

\subsection{Hilbert class field barriers (Families 00, 01, 08)}

\begin{theorem}\label{thm:hcf}
The following fixed-point obstructions hold:
\begin{enumerate}
\item \emph{(Family 00, \seqnum{A401173}.)} One has $T(x) - x = (x - 1)f(x)$, where $f(x) = x^3 + x^2 - 3x - 4$ satisfies $\disc(f) = -83$ and $f(1) = -5$. If $p > 5$, $p \neq 83$, and $\leg{-83}{p} = -1$, then $f \bmod p$ has a unique linear factor, giving a fixed point $x_0 \neq 1$ in $\Fp$, so $p$ is not a total-collapse prime. At $p = 83$, $f(x) \equiv (x - 44)^2(x - 77) \pmod{83}$.
\item \emph{(Family 01, \seqnum{A401959}.)} One has $T(z) - z = (z + 2)P_{59}(z)$, where $P_{59}(z) = z^3 + 2z - 1$ satisfies $\disc(P_{59}) = -59$ and $P_{59}(-2) = -13$. If $p \notin \{2, 13, 59\}$ and $\leg{-59}{p} = -1$, there exists a fixed point $z_0 \neq -2$ in $\Fp$. At $p = 59$, $P_{59}(z) \equiv (z - 45)^2(z - 28) \pmod{59}$.
\item \emph{(Family 08, \seqnum{A402158}.)} One has $T(z) - z = (z + 2)P_{251}(z)$, where $\disc(P_{251}) = -2^{10} \cdot 251^3$, $P_{251}(-2) = -11$, and the splitting field of $P_{251}$ is the Hilbert class field $H$ of $\Q(\sqrt{-251})$ with $\Gal(H/\Q) \cong D_7$, as computed via Ramanujan class invariants by Berndt and Chan~\cite{BerndtChan1999} and Konstantinou and Kontogeorgis~\cite{KonstantinouKontogeorgis2009}; see also Cox~\cite{Cox2013}. If $p \notin \{2, 251\}$ and $\leg{-251}{p} = -1$, the Frobenius automorphism at $p$ is a reflection in $D_7$ of cycle type $(1)(2)(2)(2)$, so $P_{251} \bmod p$ has a unique root in $\Fp$. For $p \neq 11$ this root differs from $-2$, preventing total collapse.
\end{enumerate}
\end{theorem}

\begin{proof}
All factorizations and discriminants follow by direct calculation. By Stickelberger's parity theorem~\cite{Stickelberger1897}, for any prime $p \nmid 2\disc(g)$ of a squarefree polynomial $g$ of degree $d$, one has $\leg{\disc(g)}{p} = (-1)^{d - r}$, where $r$ is the number of irreducible factors of $g \bmod p$. For $d = 3$ and Legendre symbol $-1$, we get $r = 2$, forcing the degree partition $1 + 2$ and hence a unique root in $\Fp$.

In part~(3), any odd prime inert in $\Q(\sqrt{-251})$ has Frobenius automorphism lying in the coset $D_7 \setminus C_7$, which consists of the seven reflections. Every reflection of a regular heptagon fixes one vertex and swaps the remaining six in three pairs; by Dedekind's theorem (for $p \neq 2$, since the polynomial index is $2^5$), $P_{251} \bmod p$ factors with degree pattern $(1, 2, 2, 2)$, while $p = 2$ is excluded directly since $T(0) \equiv 0 \pmod{2}$ and $T(1) \equiv 1 \pmod{2}$ whereas $-2 \equiv 0 \pmod{2}$ does not absorb $1$.
\end{proof}

\begin{corollary}\label{cor:bqf}
The imaginary quadratic fields of fundamental discriminants $D = -83$, $-59$, and $-251$ have prime class numbers $3$, $3$, and $7$, respectively, and the Galois closures of $f$, $P_{59}$, and $P_{251}$ coincide with their Hilbert class fields~\cite{Cox2013}. Because the class group is cyclic of prime order in each case, an unramified prime $p$ splitting in $\Q(\sqrt{D})$ keeps the class polynomial irreducible modulo $p$ if and only if $p$ is represented by a non-principal binary quadratic form of discriminant $D$, while at the ramified primes $p \in \{83, 59, 251\}$ each polynomial has roots in $\Fp$ distinct from the target and $p$ is represented only by the principal form. Consequently:
\begin{enumerate}
\item For Family~$00$ (\seqnum{A401173}) and $p > 5$, $x = 1$ is the unique fixed point in $\Fp$ if and only if $p = 3x^2 + xy + 7y^2$ for integers $x, y$.
\item For Family~$01$ (\seqnum{A401959}) and $p > 13$, $z = -2$ is the unique fixed point in $\Fp$ if and only if $p = 3x^2 + xy + 5y^2$.
\item For Family~$08$ (\seqnum{A402158}) and $p > 11$, $z = -2$ is the unique fixed point in $\Fp$ if and only if $p$ is represented by one of the non-principal forms $3x^2 + xy + 21y^2$, $7x^2 + xy + 9y^2$, or $5x^2 + 3xy + 13y^2$.
\end{enumerate}
In addition, the substitution $z = x^2 - 3$ maps the roots of $f(x) = x^3 + x^2 - 3x - 4$ to the roots of $z^3 + 2z^2 + 2z - 1$.
\end{corollary}

\subsection{Chebyshev--Dickson squares and permutation barriers}

\begin{theorem}\label{thm:cheb}
The following preimage barriers hold:
\begin{enumerate}
\item \emph{(Families 02 and 06; draft \seqdraft{A399326}.)} If $p > 3$ satisfies $\leg{3}{p} = -1$, then $V_3(x) \equiv 0 \pmod{p}$ holds only at $x = 0$, so the preimage basin of $0$ under $V_3^2$ and $V_9^2$ reduces to $\{0\}$. Hence every odd prime in Families~$02$ and $06$ satisfies $p \equiv \pm 1 \pmod{12}$.
\item \emph{(Families 00, 03, and 05; \seqnum{A401173}, draft \seqdraft{A399684}.)} If $p \equiv 7 \pmod{12}$, so that $\leg{-1}{p} = \leg{3}{p} = -1$, then $(u^2 - 2)^2 \equiv 1 \pmod{p}$ implies $u^2 \in \{1, 3\}$, whence $u \equiv \pm 1 \pmod{p}$, while $-1$ has no square or fourth-power root in $\Fp$. By induction along $V_2$, the backward basin of $1$ equals $\{1, -1\}$ of size~$2 < p$, excluding $p$.
\item \emph{(Dickson permutation barrier, Families 04 and 07; draft \seqdraft{A402659}.)} Let $m \in \{5, 7\}$, $p > m$, and $\gcd(m, p^2 - 1) = 1$. By Dickson's theorem~\cite{Dickson1896} (see also Lidl and Niederreiter~\cite[Ch.~7]{LidlNiederreiter1997}), $V_m$ permutes $\Fp$, with $V_m(0) = 0$ and $V_m(\pm 1) = \pm 1$. Thus $T^{-1}(0) = \{0\}$ and $T^{-1}(1) = \{\pm 1\}$ for $T = V_m^2$. If also $p \equiv 3 \pmod{4}$, then $-1$ has no preimage under $T$, so the backward basin of $\{0, 1\}$ is $\{0, 1, -1\}$ of size $3 < p$, excluding $p$.
\end{enumerate}
\end{theorem}

\begin{proof}
Parts~(1) and (2) follow from quadratic reciprocity and preimage inspection. In part~(3), since $V_m$ is a bijection on $\Fp$ fixing $0, 1, -1$, the congruence $V_m(x)^2 \equiv 0 \pmod{p}$ has only the solution $x = 0$, while $V_m(x)^2 \equiv 1 \pmod{p}$ means $V_m(x) \equiv \pm 1 \pmod{p}$, giving $x \equiv \pm 1 \pmod{p}$. When $p \equiv 3 \pmod{4}$, $-1$ is a quadratic nonresidue, so $V_m(x)^2 \equiv -1 \pmod{p}$ has no solution in $\Fp$, closing the preimage tree at $\{0, 1, -1\}$.
\end{proof}

\begin{proposition}\label{prop:halving}
By Lemma~\ref{lem:commute}, Family~$00$ (\seqnum{A401173}) is equivalent to total collapse of $u \mapsto u^4 - 2$ to $-1$; Family~$03$ (draft \seqdraft{A399684}) is equivalent to total collapse of $u \mapsto u^8 - 2$ to $-1$ (requiring in particular that $(u^8 - u - 2)/(u + 1) = u^7 - u^6 + u^5 - u^4 + u^3 - u^2 + u - 2$, of discriminant $-26522311$, have no root in $\Fp$ for $p > 3$); and Family~$05$ is equivalent to total collapse of $u \mapsto V_8(u^2)$ to $-1$.

For Family~$09$, $T_6(0) = T_6(\pm 1) = T_6(\pm 2) = 4$, and $4$ is fixed if and only if $p \mid V_6(4)^2 - 4 = 2^6 \cdot 3^3 \cdot 5^2 \cdot 13^2$. For Family~$10$, $D(x) - x = x(x - 1)(x^2 - 3x + 1)$ and $D(2 - x) = D(x)$; for odd $p$, $\Fix(D) = \{0, 1\}$ when $\leg{5}{p} = -1$ and $\{0, 1, (3 \pm \sqrt{5})/2\}$ when $\leg{5}{p} \in \{0, 1\}$, and $D$ is the diagonal restriction $x = y$ of the coordinatewise square $(x, y) \mapsto ((x^2 - 2y)^2, (y^2 - 2x)^2)$ of the $\mathrm{SL}_3$ power-trace map $(\tr A, \tr A^{-1}) \mapsto (\tr A^2, \tr A^{-2})$.
\end{proposition}

\section{Two related integer sequences (\texorpdfstring{\seqnum{A398745} and \seqnum{A401666}}{A398745 and A401666})}

\subsection{Least collapsing prime along the cubic ladder (\texorpdfstring{\seqnum{A398745}}{A398745})}

\begin{definition}\label{def:card18}
For each integer $n \ge 1$, let $a(n)$ (\seqnum{A398745}) denote the least prime $p \ge 5$ with $p > n + 1$ that is a total-collapse prime for $\mathcal{K}_n$ with target $\{-1, 0, 1\}$, or $a(n) = 0$ if no such prime exists.
\end{definition}

The condition $p > n + 1$ prevents modular aliasing, since $\mathcal{K}_n \bmod p$ depends only on $n \bmod p$; for instance, $\mathcal{K}_{119} \equiv \mathcal{K}_2 \pmod{13}$ where $13$ collapses $\mathcal{K}_2$. The initial terms of \seqnum{A398745} for $1 \le n \le 30$ are
\begin{gather*}
5, 5, 5, 7, 7, 11, 19, 19, 41, 13, 13, 17, 127, 19, 23,\\
19, 23, 31, 31, 0, 23, 31, 53, 29, 37, 89, 89, 31, 41, 67,
\end{gather*}
with $a(13) = 127$ (\seqnum{A000668}), $a(20) = 0$, $a(43) = 991$, and $a(45) = 8713$.

\begin{theorem}[Pell--Pythagorean obstruction]\label{thm:pell}
Suppose $n \ge 1$ satisfies $n^2 + (n + 1)^2 = c^2$ with $c > 0$, so that $n$ belongs to \seqnum{A001652} ($(0, 3, 20, 119, 696, 4059, 23660, \ldots)$) and $c$ belongs to \seqnum{A001653} ($(1, 5, 29, 169, 985, 5741, 33461, \ldots)$; cf.\ \seqnum{A002315} and \seqnum{A086383}). Then for every prime $p > n + 1$:
\begin{enumerate}
\item The residues $\pm c \bmod p$ are fixed points of $\mathcal{K}_n$.
\item One has $\pm c \in \{-1, 0, 1\} \pmod{p}$ if and only if $c$ is prime and $p = c$, in which case $\mathcal{K}_n(u) \equiv u(1 - 2u^2) \pmod{c}$.
\end{enumerate}
Consequently, every Pell level $n \in \seqnum{A001652}$ with $n \ge 1$ admits at most finitely many total-collapse primes ($p \le n + 1$, together with at most $p = c$ when $c$ is prime); in \seqnum{A398745}, $a(n) = 0$ whenever $c$ is composite and $a(n) \in \{0, c\}$ whenever $c$ is prime.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:cubic}, $D_{\mathrm{fix}} = c^2$ yields the integer fixed points $\pm c$. Every prime factor of $c^2 - 1 = 2n(n + 1)$ is at most $n + 1 < p$, so $p \nmid (c \mp 1)$. Moreover, $c < \sqrt{2}(n + 1) < 2(n + 1)$. Since $c$ is odd, if $c$ is composite then its least prime factor is at most $c/3 < n + 1 < p$ and its greatest prime factor is at most $c/3 < p$, so $p \nmid c$. If $c$ is prime, $p \mid c$ holds if and only if $p = c$. Finally, $2B_n = c^2 - 1 \equiv -1 \pmod{c}$ gives $B_n^{-1} \equiv -2 \pmod{c}$ and $A_n = B_n + 1 \equiv 1/2 \pmod{c}$, whence $\mathcal{K}_n(u) \equiv -2(u^3 - u/2) \equiv u(1 - 2u^2) \pmod{c}$.
\end{proof}

\begin{example}
At $n = 3$ ($c = 5$), $a(3) = 5$. At $n = 20$ ($c = 29$), $\mathcal{K}_{20} \bmod 29$ has the $4$-cycle $22 \to 12 \to 7 \to 17 \to 22$, so $a(20) = 0$. At $n = 119$ ($c = 169 = 13^2$) and $n = 696$ ($c = 985 = 5 \cdot 197$), $c$ is composite, giving $a(119) = a(696) = 0$ unconditionally. At the prime hypotenuses $c = 5741$ ($n = 4059$) and $c = 33461$ ($n = 23660$), direct evaluation exhibits cycles outside $\{-1, 0, 1\}$ (such as $1762 \to 3531 \to 3979 \to 2210 \to 1762 \pmod{5741}$), so $a(4059) = a(23660) = 0$. For the next three positive legs $n \in \seqnum{A001652}$, the hypotenuses $195025 = 5^2 \cdot 29 \cdot 269$, $1136689 = 137 \cdot 8297$, and $6625109 = 37 \cdot 179057$ are composite, giving $a(n) = 0$ as well.
\end{example}

\begin{conjecture}
In \seqnum{A398745}, $a(n) = 0$ for all $n \in \seqnum{A001652}$ with $n > 3$.
\end{conjecture}

\subsection{Sums of binary one-zero-block primes (\texorpdfstring{\seqnum{A401666}}{A401666})}

\begin{definition}\label{def:card19}
For each integer $n \ge 2$, let $b(n)$ (\seqnum{A401666}) denote the sum of all $n$-bit primes of the form $2^n - 1$ (\seqnum{A000668}) or
\[
B(n, k, s) = (2^n - 1) - 2^s(2^k - 1), \qquad 1 \le k \le n - 2, \qquad 1 \le s \le n - 1 - k,
\]
namely the odd $n$-bit prime terms of \seqnum{A100724} (whose binary expansion consists of a single circular run of $1$s and at most one internal block of $0$s; the single-zero case $k = 1$ includes primes related to \seqnum{A014234}).
\end{definition}

The initial terms of \seqnum{A401666} for $2 \le n \le 17$ are
\begin{gather*}
3, 12, 24, 119, 167, 657, 1895, 4563, 6687,\\
22176, 30913, 104134, 175320, 372369, 1203372, 2977563.
\end{gather*}

\begin{proposition}\label{prop:mod3}
For $B(n, k, s) = (2^n - 1) - 2^s(2^k - 1)$:
\begin{enumerate}
\item If $n \ge 4$ is even and $k$ is even, then $3 \mid B(n, k, s)$ and $B(n, k, s) \ge 2^{n-1} + 1 > 3$, so every prime summand of $b(n)$ for even $n \ge 4$ has odd zero-block length $k$.
\item If $n \ge 5$ is odd, $k$ is odd, and $s$ is even, then $3 \mid B(n, k, s)$ and $B(n, k, s) > 3$ is composite.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $2 \equiv -1 \pmod{3}$, one has $2^m - 1 \equiv 0 \pmod{3}$ for even $m$ and $2^m - 1 \equiv 1 \pmod{3}$ for odd $m$. Both congruences follow directly, while $B(n, k, s) \ge B(n, n - 2, 1) = 2^{n-1} + 1 \ge 9 > 3$ for $n \ge 4$.
\end{proof}

\section{Computational verification and prime tables}

In the companion C verifier~\cite{ZhukArchive2026}, exact membership of a candidate prime $p$ is decided in two stages after applying the algebraic filters of Section~3:
\begin{enumerate}
\item \emph{Certified rejection:} Brent's cycle-detection algorithm is run from deterministic starting residues with no step bound; exhibiting a directed cycle $C$ disjoint from $A$ ($C \cap A = \emptyset$) certifies that $p$ is not a total-collapse prime.
\item \emph{Certified acceptance:} An exhaustive three-color traversal of all $p$ elements of $\Fp$ verifies that every directed cycle meets $A$ ($C \cap A \neq \emptyset$, which by Lemma~\ref{lem:cycles} and Proposition~\ref{prop:singleton} is equivalent to total collapse across all $18$ families, including Family~$09$ where at $p = 7$ the $2$-cycle $0 \leftrightarrow 4$ passes through $A = \{4\}$).
\end{enumerate}

The open verification archive~\cite{ZhukArchive2026} provides standalone Julia programs for all symbolic identities and full-graph self-tests ($p < 2 \cdot 10^4$) together with the multi-threaded C verifier reproducing the $p \le 10^6$ scans. In Table~\ref{tab:terms}, $P_{\mathrm{exact}}$ denotes the bound up to which every prime $p \le P_{\mathrm{exact}}$ was tested in extended exact runs with no step cap, establishing completeness of the listed terms up to $P_{\mathrm{exact}}$. By contrast, $P_{\mathrm{scan}}$ denotes a larger interval screened by bounded-step orbit probes ($\approx 6\sqrt{p}$ to $8\sqrt{p}$ steps); above $P_{\mathrm{exact}}$, completeness remains open because an unclosed long transient does not prove an extraneous cycle. All $223$ entries in Table~\ref{tab:terms} with $p < 2 \cdot 10^9$ are certified by full-field three-color traversal of $\Fp$, and the eleventh term $p = 20900146669$ of Family~$00$ (\seqnum{A401173}) is certified by exhaustive traversal of all $(p + 1)/2 = 10450073335$ sign classes $\{x, -x\}$ using $T(-x) = T(x)$~\cite{ZhukUnital2026}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{|c|p{4.15in}|c|c|}
\hline
Fam. & Known total-collapse primes & $P_{\mathrm{exact}}$ & $P_{\mathrm{scan}}$ \\
\hline
00 & \raggedright 3, 5, 37, 59, 61, 109, 359, 5507, 2117573, 503734381, 20900146669 & $3 \cdot 10^{10}$ & $3 \cdot 10^{10}$ \\
01 & \raggedright 3, 13, 137, 761, 2719, 150083 & $10^8$ & $2 \cdot 10^9$ \\
02 & \raggedright 2, 13, 23, 83, 17929, 18121 & $10^8$ & $2 \cdot 10^9$ \\
03 & \raggedright 3, 5, 13, 23, 41, 22381, 45503, 3852347, 1801981681 & $10^8$ & $2 \cdot 10^9$ \\
04 & \raggedright 2, 3, 5, 31, 59, 61, 89, 2939, 4261, 11839, 14137859, 599999971 & $10^6$ & $2 \cdot 10^9$ \\
05 & \raggedright 3, 5, 13, 17, 23, 47, 71, 89, 193, 313, 863, 1103, 1777, 107183, 84814153, 342037921 & $10^6$ & $2 \cdot 10^9$ \\
06 & \raggedright 2, 11, 73, 1297, 6733, 7393, 658871, 1295447 & $10^6$ & $2 \cdot 10^9$ \\
07 & \raggedright 2, 3, 5, 43, 421, 1429, 6257, 49279, 1580503, 24107329 & $10^6$ & $5 \cdot 10^8$ \\
08 & \raggedright 3, 7, 17, 233, 1373, 1531, 5861, 27427, 52937, 125287 & $10^6$ & $5 \cdot 10^8$ \\
09 & \raggedright 2, 3, 5, 7, 11, 13, 17, 37, 47, 79, 131, 167, 241, 257, 129401, 390209, 4926997, 6719077, 23734297 & $10^6$ & $5 \cdot 10^8$ \\
10 & \raggedright 2, 3, 5, 7, 11, 23, 29, 31, 59, 181, 521, 1559, 2069, 5261, 6871, 9551, 19207, 1161371, 1574681, 1849721, 85268251 & $10^6$ & $5 \cdot 10^8$ \\
11 & \raggedright 5, 7, 13, 19, 31, 47, 59, 73, 151, 331, 401, 1943069, 83584483, 158450797, 1554906533 & $10^6$ & $2 \cdot 10^9$ \\
12 & \raggedright 7, 11, 17, 19, 29, 41, 53, 79, 191, 42979, 277829, 35718901 & $10^6$ & $2 \cdot 10^9$ \\
13 & \raggedright 5, 7, 13, 23, 83, 97, 383, 14239193, 82411573 & $10^6$ & $2 \cdot 10^9$ \\
14 & \raggedright 7, 17, 23, 37, 313, 8753, 72173, 2952797, 3516973, 8879231, 334677433 & $10^6$ & $2 \cdot 10^9$ \\
15 & \raggedright 5, 11, 17, 31, 41, 109, 127, 199, 719, 2731, 26317, 307067, 617579, 4348559, 4838117, 30282823, 42166321, 62371087 & $10^6$ & $2 \cdot 10^9$ \\
16 & \raggedright 5, 19, 23, 151, 1237, 11941, 761357, 6756377, 1105256599 & $10^6$ & $2 \cdot 10^9$ \\
17 & \raggedright 5, 7, 19, 23, 31, 41, 53, 61, 277, 593, 809, 911, 1489, 2053, 4943, 6301, 17393, 229139, 324119, 1262783, 2055551, 228229363 & $10^6$ & $2 \cdot 10^9$ \\
\hline
\end{tabular}
\caption{Known total-collapse primes across the $18$ families.}
\label{tab:terms}
\end{table}

Alongside exact total collapse, near-collapse primes occur where every element of $\Fp$ outside the preimage basins of one or two short cycles reaches $A$; for example, in Family~$00$ at $p = 150662749$, two cycles of lengths $3$ and $5$ have combined basin size $282$, so the target basin has density exceeding $1 - 2 \cdot 10^{-6}$.

\begin{question}
Is any of the $18$ prime sequences in Table~\ref{tab:terms} finite, or are all $18$ infinite?
\end{question}

Among uniform random maps on a $p$-element set with a distinguished fixed point, the proportion having no other cycles equals $p^{p-2}/p^{p-1} = 1/p$ by Cayley's tree formula (see Flajolet and Odlyzko~\cite{FlajoletOdlyzko1990}), and $\sum_p 1/p$ diverges, suggesting a doubly logarithmic heuristic $O(\log \log X)$ for the prime count up to $X$ (cf.\ Rosser and Schoenfeld~\cite{RosserSchoenfeld1962}). Because low-degree polynomials have structured dynatomic factorizations rather than uniform random behavior, this heuristic is not a proof; along the general cubic ladder $\mathcal{K}_n$, finiteness is proved unconditionally at every Pell level $n \in \seqnum{A001652}$ with $n \ge 1$ (Corollary~\ref{cor:n3} and Theorem~\ref{thm:pell}).

\section{Projective indexing in \texorpdfstring{$\mathrm{PG}(3, 2)$}{PG(3, 2)}}\label{sec:pg32}

We record the projective combinatorics behind the $18 = 7 + 7 + 3 + 1$ indexing of Families~$00$--$17$. Identify the $15$ points of $\mathrm{PG}(3, 2)$ with the nonzero $4$-bit integers $1, \ldots, 15$. Four-bit reversal stabilizes the central line $L_0 = \{2, 4, 6\}$ setwise ($2 \leftrightarrow 4$, $6 \mapsto 6$), and the three Fano planes in $\mathrm{PG}(3, 2)$ containing $L_0$ are
\[
L_0 \cup \{1, 3, 5, 7\}, \qquad L_0 \cup \{8, 10, 12, 14\}, \qquad L_0 \cup \{9, 11, 13, 15\},
\]
cut out by $b_3 = 0$, $b_0 = 0$, and $b_3 = b_0$. The cyclic group $C_7$ acts freely by bit-rotations on $\Ftwo^7 \setminus \{0, 127\}$, partitioning the $126$ non-constant vectors into $126/7 = 18$ orbits distributed across Hamming weights $1, \ldots, 6$ as $1 + 3 + 5 + 5 + 3 + 1$. Indexing the $7$ odd cubics $\mathcal{K}_n$ ($n \in \{1, 2, 4, 5, 6, 7, 8\}$, where $\sum_{n=1}^8 B_n = 240$ and $\sum_{n=1}^8 A_n = 248$) by the $7$ points of $\mathrm{PG}(2, 2)$, the $7$ Chebyshev--Dickson squares $V_m^2$ by its $7$ lines, Families~$01$, $03$, $08$ by the $3$ Fano planes through $L_0$, and Family~$10$ by the ambient space gives the $18$-family catalog.

\section{Summary of OEIS sequences}

Published sequences in the On-Line Encyclopedia of Integer Sequences~\cite{OEIS} introduced by this investigation are
\seqnum{A398745},
\seqnum{A401173},
\seqnum{A401666},
\seqnum{A401667},
\seqnum{A401959}, and
\seqnum{A402158};
three further sequences are currently under editorial review as OEIS drafts
\seqdraft{A399326},
\seqdraft{A399684}, and
\seqdraft{A402659}.
Existing OEIS sequences referenced in the proofs are
\seqnum{A000668},
\seqnum{A001652},
\seqnum{A001653},
\seqnum{A001844},
\seqnum{A002315},
\seqnum{A003215},
\seqnum{A014234},
\seqnum{A019434},
\seqnum{A086383}, and
\seqnum{A100724}.


\begin{thebibliography}{99}

\bibitem{BerndtChan1999}
B.~C. Berndt and H.~H. Chan, Ramanujan and the modular $j$-invariant,
\emph{Canad.\ Math.\ Bull.} \textbf{42} (1999), 427--440.

\bibitem{Cox2013}
D.~A. Cox, \emph{Primes of the Form $x^2 + ny^2$}, 2nd ed., Wiley, 2013.

\bibitem{Dickson1896}
L.~E. Dickson, The analytic representation of substitutions on a power of a prime number of letters with a discussion of the linear group,
\emph{Ann.\ of Math.} \textbf{11} (1896), 65--120.

\bibitem{FlajoletOdlyzko1990}
P.~Flajolet and A.~M. Odlyzko, Random mapping statistics, in \emph{Advances in Cryptology -- EUROCRYPT '89}, Lecture Notes in Comput.\ Sci., Vol.~434, Springer, 1990, pp.~329--354.

\bibitem{KonstantinouKontogeorgis2009}
E.~Konstantinou and A.~Kontogeorgis, Computing polynomials of the Ramanujan $t_n$ class invariants,
\emph{Canad.\ Math.\ Bull.} \textbf{52} (2009), 583--597.

\bibitem{Konyagin2016}
S.~V. Konyagin, F.~Luca, B.~Mans, L.~Mathieson, M.~Sha, and I.~E. Shparlinski, Functional graphs of polynomials over finite fields,
\emph{J.\ Combin.\ Theory Ser.\ B} \textbf{116} (2016), 87--122.

\bibitem{LidlNiederreiter1997}
R.~Lidl and H.~Niederreiter, \emph{Finite Fields}, 2nd ed., Cambridge University Press, 1997.

\bibitem{OEIS}
OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences}, published electronically at \url{https://oeis.org}, 2026.

\bibitem{RosserSchoenfeld1962}
J.~B. Rosser and L.~Schoenfeld, Approximate formulas for some functions of prime numbers,
\emph{Illinois J.\ Math.} \textbf{6} (1962), 64--94.

\bibitem{Silverman2007}
J.~H. Silverman, \emph{The Arithmetic of Dynamical Systems}, Graduate Texts in Mathematics, Vol.~241, Springer, 2007.

\bibitem{Stickelberger1897}
L.~Stickelberger, \"Uber eine neue Eigenschaft der Diskriminanten algebraischer Zahlk\"orper, in
\emph{Verhandlungen des Ersten Internationalen Mathematiker-Kongresses}, Z\"urich, 1897, pp.~182--193.

\bibitem{VasigaShallit2004}
T.~Vasiga and J.~Shallit, On the iteration of certain quadratic maps over $\mathrm{GF}(p)$,
\emph{Discrete Math.} \textbf{277} (2004), 219--240.

\bibitem{ZhukUnital2026}
I.~M. Zhuk, Unital collapse primes in arithmetic dynamics: total backward-orbit collapse for $T(x) = (x^2 - 2)^2 \bmod p$, Galois stratification, and Fermat--totient asymptotics, Zenodo preprint, 2026, \url{https://doi.org/10.5281/zenodo.23420627}.

\bibitem{ZhukArchive2026}
I.~M. Zhuk, Total-collapse primes of polynomial maps over $\mathrm{GF}(p)$: verification suite and sequence cards, Zenodo archive, 2026, \url{https://doi.org/10.5281/zenodo.23856837}; code at \url{https://github.com/Nondual-Observer/total-collapse-primes-oeis}.

\end{thebibliography}
\end{document}